\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\arrows}{\rightarrow}
\newcommand{\narrows}{\not\rightarrow}

\newcommand{\UB}{60}

\newcommand{\DOI}{\href{https://doi.org/10.5281/zenodo.23151058}{doi:10.5281/zenodo.23151058}}

\ifnum\UB=60
  \newcommand{\MM}{59}            
  \newcommand{\CFG}{cfg\_k60.json}
  \newcommand{\CFGSHA}{b15251de\ldots 7b2e}
  \newcommand{\NCELLS}{90}
  \newcommand{\NAPO}{48}
  \newcommand{\APOTEXT}{$39$ of the cells have apothem $h=619/1250=0.4952$, and the others have apothems
    between $0.0302$ and $0.466$}
  \newcommand{\NEARTEXT}{There are $204$ unordered near pairs among the $90$ listed cells
    $c_i+C(h_i)$ of Appendix~\ref{app:centres}, and none of them involves a nonzero lattice translate (all have $g=0$). They involve $44$ of the
    $90$ cells and fall into $8$ groups. In $7$ of them any two cells are near, so any two points of such a
    group are at distance less than $1$; the largest of these groups has $19$ cells, the others $3$ to $5$.
    The eighth group consists of the cells $43,56,58,61$, in which every pair except $\{58,61\}$ is near.
    Every other pair of cells is far.}
  \newcommand{\NEARMARGIN}{The smallest near margin is $(1-R^+_{6}-R^+_{80})^2-d^2>4.27\cdot10^{-3}$, for
    the cells $6$ and $80$ (apothems $0.4952$ and $0.0793$, $d=0.41542\ldots$).}
  \newcommand{\TRIPLES}{477{,}810}
  \newcommand{\FARPAIR}{$(i,j)=(58,61)$ and $g=0$, with $|c_i-c_j|^2=626837873549/500000000000$, so
    $|c_i-c_j|>1.119676$, against $1+R^+_{58}+R^+_{61}<1.114581$}
  \newcommand{\VtwoBoxes}{all but $73$ of the $40{,}000$ boxes passed at once, and those $73$ passed after
    at most five bisections ($40{,}198$ certified boxes)}
  \newcommand{\VtwoLeaves}{147{,}421{,}290}
  \newcommand{\VtwoMargin}{1.85\cdot10^{-9}}
  \newcommand{\VtwoTime}{$1049$ s}
  \newcommand{\VoneDone}{1}
  \newcommand{\INDEPNEAR}{the same $204$ near pairs}
  \newcommand{\VoneResult}{For the coloring of this note the refinement went one level further. The
    main pass ($N=20000$, $W=0.04$, $j_{\mathrm{cap}}=130$) had no failures and maximum $86$; $448$ boxes
    gave a value above $59$. After the first refinement ($4N$ boxes, $W=0.005$), $24$ of these main-pass boxes still
    had sub-boxes with a value above $59$. Each of these $24$ main-pass boxes was replaced by its $64$ sub-boxes in the
    tiling with $64N=1{,}280{,}000$ boxes, again with $W=0.005$; this left $210$ sub-boxes with the value
    $60$, which were recomputed with the narrower strip width $W=0.002$ and then all gave at most $47$.
    These $210$ sub-boxes lie in the thin range of directions from $21.24^\circ$ to $21.36^\circ$ (boxes
    $2360$--$2373$ of the main pass), the same region in which Method~2 needed its deepest bisections
    (five levels, near $21.35^\circ$). A separate script (\texttt{combine\_k60.py}, in place of
    \texttt{final\_m.py}) reads every record of all levels, checks in each the SHA-256 of the configuration
    file, the parameters $N$ and $W$ and the position in the nested tilings, and gives the certified value
    $M=59$; so Method~1 confirms Proposition~\ref{prop:claimB}.}
\else\ifnum\UB=62
  \newcommand{\MM}{61}            
  \newcommand{\CFG}{cfg\_t61.json}
  \newcommand{\CFGSHA}{04212e3b\ldots e0ac}
  \newcommand{\NCELLS}{54}
  \newcommand{\NAPO}{14}
  \newcommand{\APOTEXT}{$40$ of the cells have apothem $h=619/1250=0.4952$, and the others have apothems
    between $0.1047$ and $0.4904$}
  \newcommand{\NEARTEXT}{Exactly one pair of cells in each period is near: the cells $47$ and $54$
    of Appendix~\ref{app:centres}, whose center distance $d=0.40642\ldots$ satisfies $d+R_{47}+R_{54}<0.9890$; the
    cell $54$ (apothem $0.2959$) is a \emph{satellite} of the cell $47$. Every other pair of cells is far.}
  \newcommand{\NEARMARGIN}{The near pair has $(1-R^+_{47}-R^+_{54})^2-d^2>9.14\cdot10^{-3}$.}
  \newcommand{\TRIPLES}{171{,}990}
  \newcommand{\FARPAIR}{$(i,j)=(29,48)$ and $g=0$, with $|c_i-c_j|^2=163573702261/62500000000$, so
    $|c_i-c_j|>1.617769$, against $1+R^+_{29}+R^+_{48}<1.612743$}
  \newcommand{\VtwoBoxes}{$40{,}000$ boxes passed without bisection}
  \newcommand{\VtwoLeaves}{145{,}474{,}926}
  \newcommand{\VtwoMargin}{1.77\cdot10^{-9}}
  \newcommand{\VtwoTime}{$408$ s}
  \newcommand{\VoneDone}{0}       
  \newcommand{\INDEPNEAR}{the same near pair}
  \newcommand{\VoneResult}{For this coloring Method~1 had not been run when this version was written,
    so Theorem~\ref{thm:upper} rests on Method~2 (Section~\ref{sec:method2}) alone.}
\else\ifnum\UB=63
  \newcommand{\MM}{62}
  \newcommand{\CFG}{cfg\_h62.json}
  \newcommand{\CFGSHA}{42ad67b0\ldots 6376}
  \newcommand{\NCELLS}{53}
  \newcommand{\NAPO}{13}
  \newcommand{\APOTEXT}{$40$ of the cells have apothem $h=619/1250=0.4952$, and the others have apothems
    between $0.1047$ and $0.4904$}
  \newcommand{\NEARTEXT}{In this coloring every pair of distinct cells is far.}
  \newcommand{\NEARMARGIN}{There are no near pairs.}
  \newcommand{\TRIPLES}{165{,}678}
  \newcommand{\FARPAIR}{$(i,j)=(29,48)$ and $g=0$, with $|c_i-c_j|^2=163573702261/62500000000$, so
    $|c_i-c_j|>1.617769$, against $1+R^+_{29}+R^+_{48}<1.612743$}
  \newcommand{\VtwoBoxes}{$40{,}000$ boxes passed without bisection}
  \newcommand{\VtwoLeaves}{145{,}103{,}589}
  \newcommand{\VtwoMargin}{1.77\cdot10^{-9}}
  \newcommand{\VtwoTime}{$459$ s}
  \newcommand{\VoneDone}{1}       
  \newcommand{\INDEPNEAR}{no near pair}
  \newcommand{\VoneResult}{The main pass ($N=20000$, $W=0.04$, $j_{\mathrm{cap}}=130$) had no failures and
    maximum $83$; $182$ boxes gave a value above $62$. After the first refinement ($2289$ s) all of their
    sub-boxes gave at most $62$. The certified value is $M=62$ (\texttt{final\_m.py}), attained by
    unrefined boxes of the main pass, so Method~1 confirms Proposition~\ref{prop:claimB}.}
\else
  \newcommand{\MM}{63}
  \newcommand{\CFG}{cfg\_h63.json}
  \newcommand{\CFGSHA}{1aab4cbf\ldots 9511}
  \newcommand{\NCELLS}{52}
  \newcommand{\NAPO}{12}
  \newcommand{\APOTEXT}{$40$ of the cells have apothem $h=619/1250=0.4952$, and the others have apothems
    between $0.1047$ and $0.4904$}
  \newcommand{\NEARTEXT}{In this coloring every pair of distinct cells is far.}
  \newcommand{\NEARMARGIN}{There are no near pairs.}
  \newcommand{\TRIPLES}{159{,}484}
  \newcommand{\FARPAIR}{$(i,j)=(45,48)$ and $g=0$, with $|c_i-c_j|^2=437060357617/200000000000$, so
    $|c_i-c_j|>1.478276$, against $1+R^+_{45}+R^+_{48}<1.473249$}
  \newcommand{\VtwoBoxes}{all but $5$ of the $40{,}000$ boxes passed at once and those $5$ passed after
    at most two bisections ($40{,}008$ certified boxes)}
  \newcommand{\VtwoLeaves}{144{,}786{,}936}
  \newcommand{\VtwoMargin}{2.73\cdot10^{-9}}
  \newcommand{\VtwoTime}{$94$ min, with the machine shared with other jobs,}
  \newcommand{\VoneDone}{1}
  \newcommand{\INDEPNEAR}{no near pair}
  \newcommand{\VoneResult}{The main pass ($N=20000$, $W=0.04$, $j_{\mathrm{cap}}=130$; $879$ s) had no
    failures and maximum $83$; $170$ boxes gave a value above $63$. After the first refinement ($657$ s) two
    boxes, $8078$ and $8079$ (near $72.7^\circ$), still had sub-boxes with value $70$; at the second level
    ($N=320000$, $W=0.002$) all of these gave at most $63$. The certified value is $M=63$, attained by
    unrefined boxes of the main pass, so Method~1 confirms Proposition~\ref{prop:claimB}.}
\fi\fi\fi

\title[Erd\H{o}s Problem \#188: $7\le k\le \UB$]{Bounds for Erd\H{o}s Problem \#188: $7\le k\le \UB$}
\author{Carson Crocker}
\address{Independent researcher}
\email{carson.crocker1999@gmail.com}
\date{\today}

\begin{document}

\begin{abstract}
Let $\ell_k$ denote $k$ collinear points with consecutive distances $1$. Erd\H{o}s Problem~\#188 asks
for the least $k$ such that the plane can be colored red and blue with no two red points at
distance $1$ and no blue copy of $\ell_k$; the bounds $6\le k\le 6330$ were known. We prove
$7\le k\le \UB$. For the lower bound we show that every red/blue coloring of the plane contains two
red points at distance $1$ or a blue $\ell_6$, following the skeleton of Arman and Tsaturian's proof
in three dimensions; four distance lemmas are reduced to explicit unsatisfiable propositional
formulas, certified by DRAT proofs. For the upper bound we give an explicit periodic coloring whose
red set consists of $\NCELLS$ closed regular $24$-gons of $\NAPO$ different sizes, all of diameter less
than $0.999$, in each period, with rational centers and sizes.
\ifnum\UB<63 Any two cells are either far apart (all distances between their points exceed $1$) or
close together (all distances are less than $1$), \else Any two cells are far apart (all distances
between their points exceed $1$), \fi which is checked in exact arithmetic and rules out red unit
pairs. That every $\ell_{\UB}$ contains a red point is proved by a computer program that shows that
$\UB$ translates of the red set cover the torus, with every inclusion checked in ball arithmetic.
\ifnum\VoneDone=1 A second, separately written program, based on a reduction to one-dimensional
covering problems solved in outward-rounded interval arithmetic, confirms this. \fi The
computations, the verification code and drafts of the text were produced with AI tools under the
author's direction; all proof certificates and verification programs are public.
\end{abstract}

\maketitle

\ifnum\UB=60
\noindent\emph{Changes in this version (2026-10-15).} Corrections to the text only; no theorem, bound,
certificate or program changes. Section~\ref{sec:exact} now states that the value of the coloring is
exactly $60$, with the blue $\ell_{59}$ that the package already contained (the previous version said
the exact value was not known), and Section~\ref{sec:search} refers to it. The definition of the search
score in Section~\ref{sec:search} was off by one (it counted translates instead of one less than
that count); the definition is corrected and called a numerical proxy, and the
numbers in that section are unchanged. Section~\ref{sec:method1} now says that the $24$ boxes refined
twice are main-pass boxes. The package DOI cited is now the all-versions DOI.
\fi

\section{Introduction}

For finite configurations $K,K'\subset\E^n$, write $\E^n\arrows(K,K')$ if every red/blue coloring
of $\E^n$ contains a red congruent copy of $K$ or a blue congruent copy of $K'$, and
$\E^n\narrows(K,K')$ otherwise. Here $\ell_k$ is the configuration of $k$ collinear points with
distance $1$ between consecutive points; a copy of $\ell_2$ is a pair of points at distance $1$.
Erd\H{o}s Problem~\#188~\cite{EP188} asks for the smallest $k$ such that the plane can be colored
red and blue with no two red points at distance $1$ and no blue $\ell_k$; that is, the smallest $k$
with $\E^2\narrows(\ell_2,\ell_k)$.

Before this note the known bounds were $6\le k\le 6330$: Tsaturian~\cite{Tsa17} proved
$\E^2\arrows(\ell_2,\ell_5)$, and Currier, Mody, Xie and Zhang proved
$\E^2\narrows(\ell_2,\ell_{6330})$~\cite[Theorem~1.2]{CMXZ26}. Their planar coloring is built from the Voronoi cells of a
hexagonal lattice, scaled to have diameter slightly less than $1$, with red cells chosen at random
subject to a local rule that rules out red unit pairs. Section~\ref{sec:background} places the
problem among the known results on relations $\E^n\arrows(\ell_s,\ell_t)$ and their negations. We
prove the following.

\begin{theorem}\label{thm:lower}
Every red/blue coloring of $\E^2$ contains two red points at distance $1$ or a blue $\ell_6$.
That is, $\E^2\arrows(\ell_2,\ell_6)$.
\end{theorem}

\begin{theorem}\label{thm:upper}
There is a red/blue coloring of $\E^2$, periodic with respect to a lattice, in which no two red
points are at distance $1$ and every copy of $\ell_{\UB}$ contains a red point. That is,
$\E^2\narrows(\ell_2,\ell_{\UB})$.
\end{theorem}

\begin{corollary}
The answer $k$ to Erd\H{o}s Problem~\#188 satisfies $7\le k\le \UB$.
\end{corollary}

For Theorem~\ref{thm:lower} we follow Arman and Tsaturian~\cite{AT17}: first exclude red pairs at a
few distances, then find a monochromatic circle. Their distance lemmas use three-dimensional
circles. In the plane we obtain the distance lemmas instead from the unsatisfiability of four
propositional formulas on explicit finite point sets built from rotated patches of the triangular
lattice (Sections~\ref{sec:proof} and~\ref{sec:sets}). Remark~\ref{rem:k8} records what we know about
the next case, $\E^2\arrows(\ell_2,\ell_7)$.

For Theorem~\ref{thm:upper} the red set is a periodic union of convex cells of diameter less than
$1$, as in~\cite{CMXZ26}, where the cell framework and the hexagonal cells come from. Our cells are
nearly round (regular $24$-gons), they have $\NAPO$ different sizes, and their centers are not on a
lattice: $\NCELLS$ cells at explicit rational centers in each period of a lattice $\Gamma$
(Section~\ref{sec:colouring}). That no two red points are at distance $1$ follows from a simple rule,
checked in exact arithmetic: every two cells are either far apart or close together
(Lemma~\ref{lem:nearfar}). That there is no blue $\ell_{\UB}$ is proved by computer
(Section~\ref{sec:claimB}): the space of all copies of $\ell_{\UB}$ modulo the period is compact, and
a program checks, with every inclusion certified in ball arithmetic, that finitely many translates of
the red set cover the torus (Method~2). A second, separately written program with a different reduction
(Method~1) \ifnum\VoneDone=1 confirms the result\else is a further check, whose run for this coloring
had not been completed when this version was written\fi.

\emph{History.} An earlier draft of this note proved $k\le 166$ with a coloring of the kind used
in~\cite{CMXZ26}: $36$ red closed regular hexagons of diameter $19/20$ among the Voronoi cells of a
hexagonal lattice, in a $19\times19$ period. Cells that are nearly disks of diameter just below $1$,
centers that are free rational points instead of lattice points, and the insertion of cells into the
largest holes then gave $k\le 107$ and $k\le 85$ ($42$ equal cells per period). Red cells of
different sizes, with smaller cells in the gaps between the large ones, gave $k\le 69$ and then
$k\le 64$\ifnum\UB<64, and
further search in the same setting gave $k\le 63$\fi.\ifnum\UB<63{} The step from $63$ to $62$
comes from relaxing the rule that all cells are far apart: a small cell (a \emph{satellite}) may sit
close to another cell, so close that all distances between the two are less than $1$
(Lemma~\ref{lem:nearfar}).\fi\ifnum\UB<62{} The targeted insertion of one further cell gave
$k\le 61$\ifnum\UB<61, and a search in which satellites are inserted, moved and resized gave
$k\le 60$\fi.\fi{}
The searches are described in Section~\ref{sec:search}; they play no role in the proofs.

\subsection{Background}\label{sec:background}

Relations of the form $\E^n\arrows(K,K')$ were introduced by Erd\H{o}s, Graham, Montgomery,
Rothschild, Spencer and Straus in the series~\cite{EGMRSS73,EGMRSS75,EGMRSS75b}; the case of
$\ell_2$ against a set $K$ is their question of which $K$ must appear in blue when the red points
span no unit distance. (With more colors and $\ell_2$ in every color one obtains the
Hadwiger--Nelson problem; at least five colors are needed for the plane~\cite{deG18}.) A coloring
of $\E^n$ restricts to every plane, or subspace, of $\E^n$, so a relation $\E^d\arrows(K,K')$
implies $\E^n\arrows(K,K')$ for all $n\ge d$, and $\E^n\narrows(K,K')$ implies
$\E^d\narrows(K,K')$ for $d\le n$. Table~\ref{tab:known} lists the results we know of; most are
collected in the introduction of~\cite{CMXZ26}, to which we refer for further discussion.

\emph{$\ell_2$ against $\ell_k$ in fixed dimension.} In the plane, Erd\H{o}s et
al.~\cite{EGMRSS75} proved $\E^2\arrows(\ell_2,K)$ for every $3$-point set $K$ and
$\E^2\arrows(\ell_2,\ell_4)$; Juh\'asz~\cite{Juh79} extended the first result to every $4$-point
set, and Tsaturian~\cite{Tsa17} proved $\E^2\arrows(\ell_2,\ell_5)$. For general sets there are
small exceptions: Juh\'asz~\cite{Juh79} gave a $12$-point set $K$ with $\E^2\narrows(\ell_2,K)$, and
Csizmadia and T\'oth~\cite{CT94} an $8$-point one, a regular heptagon with its center. In three
dimensions Iv\'an~\cite{Iva79} proved, as reported in~\cite{AT17}, $\E^3\arrows(\ell_2,K)$ for every $5$-point set $K$, and Arman
and Tsaturian proved $\E^3\arrows(\ell_2,\ell_6)$~\cite{AT17} and $\E^n\arrows(\ell_2,\ell_{n+3})$
for $n\ge4$~\cite{AT17b}.

\emph{Growth with the dimension.} Szlam~\cite{Szl01} (see~\cite{CF19}) showed, using the
Frankl--Wilson theorem~\cite{FW81}, that every red/blue coloring of $\E^n$ contains a red $\ell_2$
or a blue translate of any given set of at most $2^{cn}$ points; with Raigorodskii's
bound~\cite{Rai00} this gives $\E^n\arrows(\ell_2,K)$ for $|K|\le(1.239\ldots+o(1))^n$~\cite[Section~1]{CMXZ26};
here and below $o(1)$ is as $n\to\infty$.
Conversely, Conlon and Fox~\cite{CF19} proved $\E^n\narrows(\ell_2,K)$ for every $1$-separated set
$K$ of diameter at most $R-1$ with $|K|>10^{4n}\log_2 R$ ($R>2$), in particular $\E^n\narrows(\ell_2,\ell_m)$
for $m\ge10^{5n}$; this answered a question of Erd\H{o}s et al.~\cite{EGMRSS75}. Currier, Mody, Xie
and Zhang improved this to $m>(5+o(1))^n$ (\cite[Theorem~1.1]{CMXZ26} and the remark following it).
In the plane, Erd\H{o}s and Graham~\cite{EG80} remarked without proof that some $m$ ``at most
10000000'' has $\E^2\narrows(\ell_2,\ell_m)$ (we quote this from~\cite[Section~1]{CMXZ26}; see
also~\cite{EP188}); the argument of~\cite{CF19} gives $m$ of order $10^{10}$, and
\cite[Theorem~1.2]{CMXZ26} gives $m=6330$.

\emph{Longer red progressions.} Currier, Moore and Yip~\cite{CMY24} proved that every red/blue
coloring of the plane contains a monochromatic $\ell_3$, that is, $\E^2\arrows(\ell_3,\ell_3)$.
Conlon and Fox, and independently Arman and Tsaturian, asked whether there is an $m$ with
$\E^n\narrows(\ell_3,\ell_m)$ for every $n$; Conlon and Wu~\cite{CW23} showed that there is, with
$m=10^{50}$ (as stated in~\cite{FT25}), F\"uhrer and T\'oth~\cite{FT25} lowered $m$ to $1177$, and
Currier, Moore and Yip~\cite{CMY26} to $20$. The latter also proved $\E^n\narrows(\ell_4,\ell_{14})$
and $\E^n\narrows(\ell_5,\ell_8)$ for all $n$, while $\E^n\narrows(\ell_6,\ell_6)$ goes back
to~\cite[Theorem~12]{EGMRSS73}.

\emph{Colorings.} The negative results use geometric coloring constructions, sometimes with
probabilistic choices. Those of~\cite{EGMRSS73} color a point $x$ by the residue of an integer part
of a multiple of $|x|^2$. In~\cite{CF19,CMXZ26} space is partitioned into cells of diameter less than
$1$, cells are colored red at random subject to a rule that prevents red unit pairs, and a
probabilistic argument shows that some such coloring has no blue copy of the forbidden
configuration. The coloring of the present note is explicit: its red set is a periodic union of
cells of several sizes (regular $24$-gons, which do not partition the plane), any two of which are
far apart or close together, and that every copy of $\ell_{\UB}$ meets a red cell is checked by
computer;~\cite{CMY26} gives a general framework for avoiding short progressions. Erd\H{o}s
Problem~\#188 is the planar case of the $(\ell_2,\ell_k)$ question: before this note
$6\le k\le 6330$ was known, and Theorems~\ref{thm:lower} and~\ref{thm:upper} give $7\le k\le \UB$.

\begin{table}[t]
\caption{Known results on $\E^n\arrows(\ell_s,K)$ and $\E^n\narrows(\ell_s,K)$ (red
$\ell_s$, blue $K$). Positive results in $\E^d$ hold in all $\E^n$, $n\ge d$. Rows with $o(1)$ are asymptotic statements, $o(1)\to0$ as $n\to\infty$.}\label{tab:known}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Relation & Dimension & Reference\\
\midrule
$\arrows(\ell_2,K)$, every $K$ with $|K|=3$; $\arrows(\ell_2,\ell_4)$ & $n=2$ & \cite{EGMRSS75}\\
$\arrows(\ell_2,K)$, every $K$ with $|K|=4$ & $n=2$ & \cite{Juh79}\\
$\arrows(\ell_2,\ell_5)$ & $n=2$ & \cite{Tsa17}\\
$\arrows(\ell_2,\ell_6)$ & $n=2$ & Theorem~\ref{thm:lower}\\
$\narrows(\ell_2,K)$ for some $K$ with $|K|=12$; $|K|=8$ & $n=2$ & \cite{Juh79}; \cite{CT94}\\
$\narrows(\ell_2,\ell_{6330})$ & $n=2$ & \cite[Thm.~1.2]{CMXZ26}\\
$\narrows(\ell_2,\ell_{\UB})$ & $n=2$ & Theorem~\ref{thm:upper}\\
\midrule
$\arrows(\ell_2,K)$, every $K$ with $|K|=5$ & $n=3$ & \cite{Iva79} (see~\cite{AT17})\\
$\arrows(\ell_2,\ell_6)$ & $n=3$ & \cite{AT17}\\
$\arrows(\ell_2,\ell_{n+3})$ & $n\ge4$ & \cite{AT17b}\\
$\arrows(\ell_2,K)$, every $K$ with $|K|\le(1.239\ldots+o(1))^n$ & $n\to\infty$ & \cite{Szl01,Rai00,CMXZ26}\\
$\narrows(\ell_2,\ell_m)$, $m\ge10^{5n}$ & all $n$ & \cite{CF19}\\
$\narrows(\ell_2,\ell_m)$, $m>(5+o(1))^n$ & $n\to\infty$ & \cite[Thm.~1.1]{CMXZ26}\\
\midrule
$\arrows(\ell_3,\ell_3)$ & $n=2$ & \cite{CMY24}\\
$\narrows(\ell_3,\ell_{10^{50}})$; $\narrows(\ell_3,\ell_{1177})$; $\narrows(\ell_3,\ell_{20})$ & all $n$ & \cite{CW23}; \cite{FT25}; \cite{CMY26}\\
$\narrows(\ell_4,\ell_{14})$; $\narrows(\ell_5,\ell_8)$ & all $n$ & \cite{CMY26}\\
$\narrows(\ell_6,\ell_6)$ & all $n$ & \cite[Thm.~12]{EGMRSS73}\\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of the lower bound}\label{sec:proof}

Call a red/blue coloring of the plane \emph{good} if it contains no two red points at distance $1$
and no blue $\ell_6$. We show that no good coloring exists.

\begin{lemma}\label{lem:ladder}
In a good coloring, no two red points are at distance $d$, for each $d\in\{4,3,2,6\}$.
\end{lemma}

The four cases are proved in the order $d=4,3,2,6$, and the case $d$ uses only the cases before it.

\begin{proof}
Identify the plane with $\C$. For each $d\in\{4,3,2,6\}$ let $D'(d)$ be the set of earlier
distances: $D'(4)=\emptyset$, $D'(3)=\{4\}$, $D'(2)=\{4,3\}$, $D'(6)=\{4,3,2\}$.
In Section~\ref{sec:sets} we give a finite set $S_d\subset\C$ containing $0$ and $d$ together with a
propositional formula $F_d$ in one variable $r_x$ (``$x$ is red'') for each $x\in S_d$. The formula
$F_d$ is a conjunction of clauses of the following four kinds:
\begin{enumerate}
\item[(i)] the unit clauses $r_0$ and $r_d$;
\item[(ii)] $\neg r_x\vee\neg r_y$ for certain pairs $x,y\in S_d$ with $|x-y|=1$;
\item[(iii)] $r_{x}\vee r_{x+u}\vee\dots\vee r_{x+5u}$ for certain $x\in S_d$ and $|u|=1$ with all six
points in $S_d$;
\item[(iv)] $\neg r_x\vee\neg r_y$ for certain pairs $x,y\in S_d$ with $|x-y|\in D'(d)$.
\end{enumerate}
Each $F_d$ is unsatisfiable (Section~\ref{sec:sets}).

Suppose the case $d$ fails, so a good coloring has red points $p,q$ with $|p-q|=d$, and assume the
earlier cases hold. The map $\phi(z)=p+(q-p)z/d$ is an orientation-preserving isometry of $\C$ with
$\phi(0)=p$ and $\phi(d)=q$. Set $r_x$ true if and only if $\phi(x)$ is red. Clauses (i) hold because
$p,q$ are red. Clauses (ii) hold because the coloring has no red pair at distance $1$. Clauses (iii)
hold because $\phi$ maps $\{x,x+u,\dots,x+5u\}$ onto a copy of $\ell_6$, which is not all blue.
Clauses (iv) hold by the earlier cases. So $F_d$ is satisfiable, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Suppose a good coloring exists. Not every point is blue, since the plane contains an $\ell_6$; let
$A$ be red. Let $u$ be any unit vector. The points $A+u,A+2u,\dots,A+6u$ form an $\ell_6$, so one of
them is red. Its distance from $A$ is $j\in\{1,\dots,6\}$. The case $j=1$ is excluded because the
coloring has no red pair at distance $1$, and $j\in\{2,3,4,6\}$ is excluded by
Lemma~\ref{lem:ladder}. Hence $A+5u$ is red for every unit vector $u$, so the whole circle of radius
$5$ about $A$ is red. This circle contains two points at distance $1$, a contradiction.
\end{proof}

\section{The point sets and the certificates for the lower bound}\label{sec:sets}

Let $\omega=e^{i\pi/3}$, so $\omega^2=\omega-1$, and let
\[
H_R=\{a+b\omega:\ a,b\in\Z,\ \max(|a|,|b|,|a+b|)\le R\},
\]
a hexagonal patch of the triangular lattice with $3R^2+3R+1$ points. We use two rotations by unit
complex numbers,
\[
\rho_M=\frac{5+\sqrt{-11}}{6}\quad(\cos=5/6),\qquad \rho_7=\frac{5+3\omega}{7}\quad(\cos=13/14).
\]
The first is the Moser-spindle angle, the rotation about the origin that moves a lattice point at
distance $\sqrt3$ by exactly $1$. The second moves a lattice point at distance $\sqrt7$ by exactly
$1$. With $\bar\rho$ denoting complex conjugation, define the Minkowski unions
\begin{align*}
S &= H_6\ \cup\ (H_6+\rho_M H_3)\ \cup\ (H_6+\bar\rho_M H_3),\\
S' &= S\ \cup\ (H_6+\rho_7 H_3)\ \cup\ (H_6+\bar\rho_7 H_3).
\end{align*}
We take $S_4=S_3=S$ ($8{,}899$ points) and $S_2=S_6=S'$ ($11{,}797$ points). All points lie in the
field $K=\Q(\omega,\sqrt{-11})$ of degree $4$ over $\Q$; each point is stored exactly as an integer
$4$-tuple $(a,b,c,e)$ representing $\bigl((a+b\omega)+(c+e\omega)\sqrt{-11}\bigr)/42$. Since
$\{1,\omega,\sqrt{-11},\omega\sqrt{-11}\}$ is a $\Q$-basis of $K$, equal tuples are equal points, and
with the embedding $\sqrt{-11}\mapsto i\sqrt{11}$,
\[
4\cdot 42^2\,|z|^2=(2a+b)^2+3b^2+11(2c+e)^2+33e^2+4(bc-ae)\sqrt{33},
\]
so every distance condition in the formulas can be checked in integer arithmetic.

The clauses use a finite set $U$ of unit vectors (up to sign): all unit differences between points
of the set within distance $2.2$ of the origin, each verified to have norm exactly $1$ in $K$. This
gives $|U|=15$ for $S$ and $|U|=21$ for $S'$. The clauses of type (ii) are the pairs $\{x,x+u\}$,
type (iii) the progressions $x,x+u,\dots,x+5u$, and type (iv) the pairs $\{x,x+d'u\}$ for
$d'\in D'(d)$, over all $u\in U$ and all $x$ such that the points lie in the set. Using only some of
the valid constraints is harmless: any clause set in which every clause is of type (i)--(iv) suffices
for the proof of Lemma~\ref{lem:ladder}.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Lemma & Points & $|U|$ & Clauses (ii) & (iii) & (iv) & Total & DRAT proof\\
\midrule
$d=4$ & 8{,}899  & 15 & 62{,}004 & 16{,}380 & --- & 78{,}386 & 57.6 MB\\
$d=3$ & 8{,}899  & 15 & 62{,}004 & 16{,}380 & 22{,}863 & 101{,}249 & 3.3 MB\\
$d=2$ & 11{,}797 & 21 & 79{,}368 & 27{,}672 & 89{,}181 & 196{,}223 & 3.8 kB\\
$d=6$ & 11{,}797 & 21 & 79{,}368 & 27{,}672 & 150{,}624 & 257{,}666 & 1.9 kB\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}lrrrr@{}}
\toprule
Lemma & Earlier distances & Solve time & Check time & Clauses in core\\
\midrule
$d=4$ & ---     & 1854 s & 464 s & 46{,}695\\
$d=3$ & 4       & 106 s  & 107 s & 18{,}776\\
$d=2$ & 4, 3    & 3.4 s  & 68 s  & 117\\
$d=6$ & 4, 3, 2 & 5.4 s  & 85 s  & 108\\
\bottomrule
\end{tabular}
\caption{The four formulas. Totals include the two unit clauses (i). The type (iv) counts split as
$35{,}559+53{,}622$ (distances $4,3$) for $d=2$ and $35{,}559+53{,}622+61{,}443$ (distances $4,3,2$)
for $d=6$. Proofs are binary DRAT produced by CaDiCaL~1.5.3~\cite{BFFH20} through PySAT~\cite{IMM18};
checks are by \texttt{drat-trim}~\cite{WHH14}. Times are wall-clock on a shared laptop and are only
indicative; with local copies of the files, \texttt{drat-trim} checks $d=4$ in about $260$ s and
each of the others in under $5$ s.}
\label{tab:sets}
\end{table}

\begin{remark}
The two smallest proofs have unsatisfiable cores of $117$ and $108$ clauses, small enough in
principle to be written out as a case analysis by hand. The case $d=4$ is the hard one: its core has
$46{,}695$ clauses, and it is the only lemma that uses no earlier distance.
\end{remark}

The certificates were checked by the construction pipeline; by a separate verifier written from the
data files alone, with its own field arithmetic and its own solvers (Glucose and Lingeling), which
also produced and checked its own DRAT proofs for $d=2,3,6$; by a separate AI-assisted review, which re-ran
\texttt{drat-trim} on all four proofs; and by an independent re-check with a different AI system,
which regenerated the two point sets, checked every clause in exact arithmetic and re-solved all four
formulas as unsatisfiable with its own SAT solver. None found an error. We
also converted the four DRAT proofs to LRAT with \texttt{drat-trim -L} and checked them with
\texttt{lrat-check}; the LRAT files are in the public package, so they can also be checked by a
formally verified LRAT checker~\cite{CHHKS17}, which we have not done.

\begin{remark}[Towards $k\ge 8$]\label{rem:k8}
For $t>0$ let $L_t$ be the statement: a red/blue coloring of the plane with no red pair at
distance $1$ and no blue $\ell_7$ has no two red points at distance $t$. With $\ell_7$ in place of
$\ell_6$ in the clauses (iii), the method of Lemma~\ref{lem:ladder} gives the following conditional
statements; for each, the clauses were checked in exact arithmetic by a separate script and a DRAT
(or DRUP) proof was verified by \texttt{drat-trim}. On the set $S'$, $L_3$ implies each of $L_2$,
$L_4$, $L_6$, $L_7$, and $L_7$ implies $L_3$; and a formula on $43$ points (a red point $0$ and the
points $ju$, $1\le j\le 7$, for six exact unit vectors $u$) shows that a coloring with no red pair at
distance $1,2,3,4$ or $6$ has a blue $\ell_7$. Hence $k\ge 8$ would follow from the single lemma $L_3$.
In the larger $\Z$-module $M=\Z[\omega]+\sum_\rho(\rho\,\Z[\omega]+\bar\rho\,\Z[\omega])$,
$\rho\in\{\rho_M,\rho_7,\rho_{10}\}$ with $\rho_{10}=(1+3\sqrt{-11})/10$ (cosine $1/10$), which lies in
$K$ and contains $63$ unit vectors up to sign, the same method proves $L_{\sqrt{21}}\Rightarrow L_3$,
$L_3\Rightarrow L_{\sqrt{21}}$ and $L_{\sqrt{19}}\wedge L_{\sqrt{21}}\Rightarrow L_3$ (on sets of
$20{,}941$, $20{,}941$ and $11{,}503$ points built like $S'$). So $L_{\sqrt{21}}$ would also suffice. We have proved neither
$L_3$ nor $L_{\sqrt{21}}$. The $\Z$-module $M'$ generated by
$S'$ has a homomorphism $\phi\colon M'\to\Z/5$ that is nonzero on every unit vector of $M'$ (given explicitly, with a
checker, in the package~\cite{Zen188}), and coloring $x\in M'$ red if and only if $\phi(x)=0$ gives no red unit pair and
no blue $\ell_7$ inside $M'$, since five consecutive points of a unit progression in $M'$ meet every
residue class. So no finite subset of $M'$ can yield a contradiction from the constraints ``no red
unit pair'' and ``no blue $\ell_7$'' together with one prescribed red point; in particular
$\E^2\arrows(\ell_2,\ell_7)$ cannot be proved in this way inside $M'$. In $M$ this particular
obstruction disappears: $\rho_{10}+\bar\rho_{10}=1/5$ lies in $M$, so every homomorphism $M\to\Z/5$
vanishes on the unit vector $1$. This does not show that some finite subset of $M$ gives an
unsatisfiable formula.
\end{remark}

\section{The coloring for the upper bound}\label{sec:colouring}

Let
\[
P_1=\Bigl(\frac{15620641}{10^6},\,0\Bigr),\qquad P_2=\Bigl(\frac{7980039}{10^6},\,\frac{13537743}{10^6}\Bigr),
\qquad \Gamma=\Z P_1+\Z P_2 ,
\]
and write $L=15.620641$, $H=13.537743$ and $P_2=(P_{2x},H)$ with $P_{2x}=7.980039$; so $P_2$ points in
the direction $59.48\ldots^\circ$. The fundamental parallelogram
$F=\{\alpha P_1+\beta P_2:\ \alpha,\beta\in[0,1)\}$ spanned by $P_1$ and $P_2$ is a fundamental domain
of $\Gamma$, of area $LH=211.468\ldots$.

For $0\le k\le 11$ let $n_k=(\cos\psi_k,\sin\psi_k)$ with $\psi_k=(2k+1)\pi/24$, and for $h>0$ let
\[
C(h)=\bigl\{q\in\R^2:\ |n_k\cdot q|\le h\ \text{ for } k=0,\dots,11\bigr\},
\]
the closed regular $24$-gon with center $0$, inradius (apothem) $h$ and circumradius
$R(h)=h/\cos(\pi/24)$, whose vertices point in the directions $15m^\circ$. Thus
$D(0,h)\subseteq C(h)\subseteq D(0,R(h))$, where $D(z,r)$ is the closed disk of radius $r$ about $z$.
Let $c_1,\dots,c_{\NCELLS}$ be the rational points and $h_1,\dots,h_{\NCELLS}$ the rational apothems
listed in Appendix~\ref{app:centres}, put $R_i=R(h_i)$, and define
\[
\mathrm{RED}=\bigcup_{g\in\Gamma}\ \bigcup_{i=1}^{\NCELLS}\,\bigl(c_i+g+C(h_i)\bigr),\qquad
\mathrm{BLUE}=\R^2\setminus\mathrm{RED}.
\]
We call the sets $c_i+g+C(h_i)$ the \emph{red cells} and $c_i+g$ their \emph{centers}. The coloring is
invariant under translation by $\Gamma$. There are $\NAPO$ different apothems: \APOTEXT. Every $h_i$ is
at most $0.4952$, so $R_i<0.4994731$ and every cell has diameter $2R_i<0.998947$.
Figure~\ref{fig:period} shows one period. The same data are in the file \texttt{\CFG} of the
package~\cite{Zen188} (SHA-256 \texttt{\CFGSHA}).

\begin{figure}[h]
\centering
\input{period_fig_\UB.tex}
\caption{Illustration of one period of the coloring, drawn in floating point from \texttt{\CFG}. The
dashed parallelogram is the fundamental domain $F$ spanned by $P_1$ and $P_2$; the dark cells are the
cells $c_i+g_i+C(h_i)$, with $g_i\in\Gamma$ chosen so that the center lies in $F$, and the light ones
are some of their other translates.\ifnum\UB=62{} The two cells of the near pair are drawn in
orange.\fi\ifnum\UB=60{} The $44$ cells that belong to near pairs are drawn in orange.\fi}
\label{fig:period}
\end{figure}

\begin{remark}[Other cell shapes]\label{rem:shapes}
Claim~A below uses only $c_i+g+C(h_i)\subseteq D(c_i+g,R_i)$, and the second proof of Claim~B
(Section~\ref{sec:method2}) uses only $D(c_i+g,h_i)\subseteq c_i+g+C(h_i)$. So
Theorem~\ref{thm:upper}, with the bound $\UB$, holds for every coloring whose red set is
$\bigcup_{g,i}(C_i+g)$ with $D(c_i,h_i)\subseteq C_i\subseteq D(c_i,R_i)$, for instance for the
$24$-gons in any orientation or for the closed disks of radius $h_i$. The inclusion tests of the second
proof are strict, so it in fact uses only the open disks:
$\mathrm{RED}\supseteq\bigcup_{g,i}D^\circ(c_i+g,h_i)$, where $D^\circ(z,r)$ is the open disk
(Section~\ref{sec:method2}). Hence the same conclusion holds when $D(c_i,h_i)$ is replaced by
$D^\circ(c_i,h_i)$ in the hypothesis, for instance for the open disks of radius $h_i$. The first proof
of Claim~B (Section~\ref{sec:method1}) is written for the $24$-gons $C(h_i)$ above.
\end{remark}

\subsection*{Claim A: no two red points are at distance $1$}

The cells of~\cite{CMXZ26} are pairwise far apart. We also allow pairs of cells that are close
together.

\begin{lemma}[Near or far]\label{lem:nearfar}
Let $\mathrm{RED}=\bigcup_{\alpha\in A}Q_\alpha$, where each piece $Q_\alpha$ lies in a closed disk
$D(z_\alpha,r_\alpha)$ with $2r_\alpha<1$. Call two distinct indices $\alpha,\beta$ \emph{far} if
$|z_\alpha-z_\beta|>1+r_\alpha+r_\beta$, and \emph{near} if $|z_\alpha-z_\beta|+r_\alpha+r_\beta<1$.
If every two distinct indices are far or near, then no two points of $\mathrm{RED}$ are at distance $1$.
\end{lemma}

\begin{proof}
Let $p\in Q_\alpha$ and $q\in Q_\beta$. If $\alpha=\beta$, then $|p-q|\le 2r_\alpha<1$. Otherwise
$|p-z_\alpha|\le r_\alpha$ and $|q-z_\beta|\le r_\beta$, so
$|z_\alpha-z_\beta|-r_\alpha-r_\beta\le|p-q|\le|z_\alpha-z_\beta|+r_\alpha+r_\beta$. If $\alpha,\beta$
are far, the left-hand side exceeds $1$; if they are near, the right-hand side is less than $1$.
\end{proof}

So the distances between the points of two far pieces are all greater than $1$, and those between the
points of two near pieces are all less than $1$. Near pieces may overlap; the lemma does not need
disjoint pieces. The extra freedom matters: a small cell can sit next to a large one, inside the
annulus of width $1$ around it from which all far cells are excluded.

\begin{proposition}[Claim A]\label{prop:claimA}
The red cells, with $z=c_i+g$ and $r=R_i$, satisfy the hypothesis of Lemma~\ref{lem:nearfar}. Hence no
two red points are at distance $1$. \NEARTEXT
\end{proposition}

\begin{proof}
Let $c^+$ be a rational number with $c^+>1/\cos(\pi/24)$ (checked in Arb) and put $R_i^+=h_ic^+$, so
$R_i<R_i^+$, and $2R_i^+<0.998947$ is checked exactly. Two cells that are far, or near, with the radii
$R^+_i$ are far, or near, with the radii $R_i$. By periodicity it suffices to consider pairs of cells
with centers $c_i+g$ and $c_j$, $g\in\Gamma$, $(i,g)\ne(j,0)$. Let $X$ and $Y$ be the exact widths of the
ranges of the $x$- and $y$-coordinates of the centers $c_1,\dots,c_{\NCELLS}$ and put
$D=X+Y+1+2\max_iR_i^+$. If $|c_i+g-c_j|\le 1+R_i^++R_j^+$, then $|g|\le|c_i-c_j|+1+2\max_iR_i^+\le D$; all
other pairs are far. A program (\texttt{claimA\_nf.py}) lists the $59$ translates $g=aP_1+bP_2$ with
$|b|\le\lfloor D/H\rfloor+1$ and, for each such $b$,
$\lfloor(-D-bP_{2x})/L\rfloor-1\le a\le\lceil(D-bP_{2x})/L\rceil+1$; these contain every $g$ whose two
coordinates are at most $D$ in absolute value, hence every $g$ with $|g|\le D$. For each such $g$ and
each pair $(i,j)$ with $(i,g)\ne(j,0)$ ($\TRIPLES$ triples) it computes $q=|c_i+g-c_j|^2$ in exact
rational arithmetic. It classifies the pair as near if $1-R_i^+-R_j^+>0$ and $q<(1-R_i^+-R_j^+)^2$, and
otherwise requires $q>(1+R_i^++R_j^+)^2$, that is, that the pair is far. All triples pass. The smallest
margin among the far pairs is attained for \FARPAIR. \NEARMARGIN
\end{proof}

\ifnum\UB=64
Two further programs (\texttt{claimA.py}, written for colorings in which all pairs are far, and the
first part of the Method~1 verifier) check the same statement with their own windows and their own
rigorous bounds on the $R_i$, and find the same closest pair.
\else
A second program, \texttt{indep\_nearfar.py}, which was written separately, in an AI-assisted
review of \texttt{claimA\_nf.py}, checks the same statement in exact rational arithmetic only: it bounds $\pi$ by
Machin's formula and $\cos(\pi/24)$ from below by a truncated Taylor series, so it uses its own rational
upper bound for the $R_i$; and it uses its own window: for each pair $(i,j)$, every $g\in\Gamma$ for which
both coordinates of $c_i+g-c_j$ are at most $1+2\max_iR_i$ in absolute value. It finds no pair that is
neither near nor far, \INDEPNEAR{} and the same closest far pair.
\fi

\section{Claim B: every $\ell_{\UB}$ contains a red point}\label{sec:claimB}

\begin{proposition}[Claim B]\label{prop:claimB}
For every $x\in\R^2$ and every unit vector $u$, at least one of the points $x,x+u,\dots,x+\MM u$ is
red. Hence the coloring of Section~\ref{sec:colouring} has no blue $\ell_{\UB}$.
\end{proposition}

Proposition~\ref{prop:claimB} is proved by computation with Method~2 (Section~\ref{sec:method2}).
Method~1 (Section~\ref{sec:method1}) is a separately written second check with a different reduction;
\ifnum\VoneDone=1 it confirms the proposition\else for this coloring its run had not been completed
when this version was written\fi. We first state the common reduction, which is rigorous, and then the
two methods and what exactly each of them checks.

\subsection{Common reduction}
Write $u(\theta)=(\cos\theta,\sin\theta)$ and, for an integer $M$, let $B(M)$ be the statement: for
every $x\in\R^2$ and every $\theta\in[0,\pi]$ some point $x+ju(\theta)$ with $0\le j\le M$ is red. A
copy of $\ell_{M+1}$ with direction $\theta+\pi$ is also a copy with direction $\theta$ (start from
its other end), so $B(M)$ implies that every copy of $\ell_{M+1}$ contains a red point. We show
$B(\MM)$. The following reformulation is immediate, since $x+ju\in\mathrm{RED}$ if and only if
$x\in\mathrm{RED}-ju$.

\begin{lemma}\label{lem:torus}
Let $u$ be a unit vector and $M\ge0$. There is a start $x$ with $x,x+u,\dots,x+Mu$ all blue if and
only if the $M+1$ translates $\mathrm{RED}-ju$, $0\le j\le M$, do not cover $\R^2$. Since
$\mathrm{RED}$ is $\Gamma$-periodic, this holds if and only if their images do not cover the torus
$\R^2/\Gamma$, that is, if and only if they do not cover some (equivalently, every) fundamental domain
of $\Gamma$.
\end{lemma}

Both methods cover the directions by finitely many closed intervals (``boxes'') and, for each box,
cover a fundamental domain of $\Gamma$ by finitely many pieces, each of which is shown to lie in
$\mathrm{RED}-ju(\theta)$ for one $j\le \MM$ and \emph{all} $\theta$ in the box. They differ in the
direction boxes, the fundamental domain, the shape of the pieces and the enclosure of the red set,
and in the code.

\subsection{Method 1: strips and one-dimensional coverings}\label{sec:method1}
This is the method of an earlier draft of this note, generalized to a rational period lattice, to
$24$-gonal cells and to cells of different sizes.

\emph{Direction boxes.} Fix $N$, let $\eta=\pi/(2N)$ and, for $0\le i<N$, let
$\Theta_i=[2i\eta,(2i+2)\eta]$ with center $\theta_i=(2i+1)\eta$; these cover $[0,\pi]$. Put
$e=u(\theta_i)$, $n=u(\theta_i+\pi/2)$ and write points in the frame $(e,n)$: $x=se+tn$. If
$\theta=\theta_i+\varphi$ with $|\varphi|\le\eta$, then
$x+ju(\theta)=(s+j\cos\varphi)\,e+(t+j\sin\varphi)\,n$, with $0\le 1-\cos\varphi\le\eta^2/2$ and
$|\sin\varphi|\le\eta$. Hence, if $t\in[t_0,t_1]$, the $j$-th point lies in the closed rectangle
\[
Q_j(s)=\bigl[s+j-j\eta^2/2,\ s+j\bigr]\times\bigl[t_0-j\eta,\ t_1+j\eta\bigr]
\qquad\text{(frame coordinates)} .
\]

\emph{Rectangles in cells.} Let $Z=\sigma_Z e+\tau_Z n$ be the center of a red cell, with apothem $h_Z$,
and let $A_k=n_k\cdot e=\cos(\psi_k-\theta_i)$ and $B_k=n_k\cdot n=\sin(\psi_k-\theta_i)$. (The program
checks that its enclosure of every $A_k$ excludes $0$ and reports a failure otherwise.) For a relative
height $\tau$, the constraints $|\sigma A_k+\tau B_k|\le h_Z$ say that $\sigma$ lies in the closed
interval with endpoints $(\pm h_Z-\tau B_k)/A_k$; let $L(\tau)$ be the largest of the twelve lower
endpoints and $U(\tau)$ the smallest of the twelve upper endpoints. Then the horizontal section of
$Z+C(h_Z)$ at height $\tau_Z+\tau$ is $[\sigma_Z+L(\tau),\sigma_Z+U(\tau)]$ (empty if $L>U$). Since
$Z+C(h_Z)$ is convex, a rectangle $[\sigma',\sigma'']\times[\tau',\tau'']$ lies in it if and only if its
four corners do, that is, if and only if $[\sigma',\sigma'']$ lies in both sections at the heights
$\tau'$ and $\tau''$. For each cell and each strip $[t_0,t_1]$ (below) the program first determines a
candidate window $j_0\le j\le j_1$ of indices (omitting an index is conservative, see below), and then uses the single
enlarged height range $[\tau',\tau'']=[t_0-j_1\eta,\ t_1+j_1\eta]$, which contains
$[t_0-j\eta,\,t_1+j\eta]$ for every $j\le j_1$. With
$a_Z=\max\bigl(L(\tau'-\tau_Z),L(\tau''-\tau_Z)\bigr)$ and
$b_Z=\min\bigl(U(\tau'-\tau_Z),U(\tau''-\tau_Z)\bigr)$ put
\[
I_{Z,j}=\bigl[\,\sigma_Z+a_Z-j+j\eta^2/2,\ \ \sigma_Z+b_Z-j\,\bigr]\qquad(j_0\le j\le j_1).
\]
If $s\in I_{Z,j}$ then $Q_j(s)\subseteq Z+C(h_Z)$, so for \emph{every} start $x=se+tn$ with
$t\in[t_0,t_1]$ and every direction $\theta\in\Theta_i$ the point $x+ju(\theta)$ is red. (The enlarged
range only shrinks the intervals, so it is conservative; empty intervals are discarded.)

\emph{Strips.} Let $[t_{\min},t_{\max}]$ contain the range of $t$ over the fundamental parallelogram
$F$ (Section~\ref{sec:colouring}), and cover it by consecutive closed strips
$[t_0,t_1]$ of width $W$ (the last one possibly longer), each starting exactly where the previous one
ends. For each strip let $[s_{\min},s_{\max}]$ contain the range of $s$ over the part of the closure
$\bar F$ in the strip. These enclosures are computed as follows. Since $t$ is linear, its range over
$\bar F$ is attained at the vertices $0,P_1,P_1+P_2,P_2$. The set $\bar F\cap\{t_0\le t\le t_1\}$ is a
convex polygon whose vertices lie on the edges of $\bar F$, so its range of $s$ is attained on the
edges: a point $v+\lambda(v'-v)$ of the edge from $v$ to $v'$ with $t\in[t_0,t_1]$ has
$\lambda\in[0,1]\cap([t_0,t_1]-t(v))/(t(v')-t(v))$ (or $\lambda\in[0,1]$ if the enclosure of
$t(v')-t(v)$ contains $0$), and then $s=s(v)+\lambda(s(v')-s(v))$; $[s_{\min},s_{\max}]$ is the hull of
these four enclosures, and the strip is skipped only if all four are empty, in which case it does not
meet $\bar F$.
For $s\in[s_{\min},s_{\max}]$ let $f(s)$ be the least $j<j_{\mathrm{cap}}$ such that
$s\in I'_{Z,j}$ for some red cell $Z$ near the strip, where $I'_{Z,j}\subseteq I_{Z,j}$ are the
computed intervals. The intervals are closed, so $f_{\max}=\max_s f(s)$ is found exactly by sorting
their endpoints; if some piece of $[s_{\min},s_{\max}]$ is not covered, the program reports a failure.
Then every progression with start in the part of $F$ over the strip and direction in $\Theta_i$ has a
red point with index at most $f_{\max}$. Taking the maximum over all strips and boxes gives an $M$
for which $B(M)$ holds.

\emph{Arithmetic.} All quantities on which the conclusion depends---the frame coordinates of the
centers and of the vertices of $F$, the range $[t_{\min},t_{\max}]$, the ranges $[s_{\min},s_{\max}]$
of the strips, $A_k$, $B_k$, the sections $L$, $U$, the losses $j\eta$ and $j\eta^2/2$, and the
endpoints of $I'_{Z,j}$---are computed in interval arithmetic with IEEE-754 double precision and
outward rounding after every operation, starting from enclosures of $\cos\theta_i$, $\sin\theta_i$,
$\cos(\psi_k-\theta_i)$, $\sin(\psi_k-\theta_i)$ and $\eta$ computed with the ball arithmetic library
Arb~\cite{Joh17} (via python-flint) at $128$ bits and converted to doubles from their exact endpoints,
and from outward-rounded enclosures of the exact rationals $P_1$, $P_2$, $c_i$ and $h_i$; each cell
uses the enclosure of its own apothem. The program checks that every enclosure is finite, that each
strip starts at the endpoint of the previous one (the same double), the first at $t_{\min}$, and that
the last ends at or above $t_{\max}$; otherwise it reports a failure. The enclosures of $t_{\min}$,
$t_{\max}$, $s_{\min}$, $s_{\max}$ are enlarged by a further $10^{-7}$, which is not needed for rigour.
The remaining choices are conservative: the program decides by floating-point estimates which cells
and which values of $j$ it tries for a strip (using the bounding radius $1/2$ for every cell, which is
valid because every $R_i<1/2$, checked in Arb), and omitting a cell or a value of $j$ can only
increase $f$ or cause a failure; a strip that would need $j\ge j_{\mathrm{cap}}$ is reported as a
failure.

\emph{Refinement and result.} The main pass uses $N=20000$, $W=0.04$ and $j_{\mathrm{cap}}=130$. Each
box that fails or gives a value above $\MM$ is replaced by its four sub-boxes in the tiling with $4N$
boxes (which are nested and cover it exactly), recomputed with $W=0.005$ and $j_{\mathrm{cap}}=160$; a
sub-box that still fails or exceeds $\MM$ is replaced in the same way by its four sub-boxes in the
tiling with $16N$ boxes, recomputed with $W=0.002$. A final script (\texttt{final\_m.py}) reads all
records, checks for each one the SHA-256 of the configuration file and its position in the nested
tilings, and prints the maximum of the values at the finest level used; $B(M)$ holds for this
maximum $M$. \VoneResult

\subsection{Method 2: covering the torus by disks}\label{sec:method2}
The second program was written from the definition of the coloring alone, without access to the
code of Method~1, and uses Lemma~\ref{lem:torus} directly, with only the inscribed disks:
$\mathrm{RED}\supseteq\bigcup_{g,i}D(c_i+g,h_i)$. (Its generalization to cells of different sizes was
also made without access to Method~1.)

\emph{Direction boxes.} The interval $[0,3.1416]\supseteq[0,\pi]$ is split into $40{,}000$ consecutive
boxes $[\theta_l,\theta_h]$ whose endpoints are binary floating-point numbers; let $\theta_m$ be the
(floating-point) midpoint and $\delta=\max(\theta_h-\theta_m,\ \theta_m-\theta_l)$, computed exactly.
For every $\theta$ in the box, $|u(\theta)-u(\theta_m)|\le|\theta-\theta_m|\le\delta$, hence
\[
D\bigl(c_i+g-ju(\theta_m),\ h_i-j\delta\bigr)\subseteq D(c_i+g,h_i)-ju(\theta)\subseteq\mathrm{RED}-ju(\theta).
\]
The same holds for the open disks: $D^\circ(c_i+g-ju(\theta_m),h_i-j\delta)\subseteq
D^\circ(c_i+g,h_i)-ju(\theta)$. By Lemma~\ref{lem:torus}, $B(\MM)$ holds for all directions of the box
if the disks $D(c_i+g-ju(\theta_m),h_i-j\delta)$, $g\in\Gamma$, $1\le i\le \NCELLS$, $0\le j\le \MM$,
cover a fundamental domain. A box that fails is replaced by its two halves $[\theta_l,\theta_m]$ and
$[\theta_m,\theta_h]$.

\emph{Squares.} As an implementation detail, this program covers the rectangle
$F_0=[0,L)\times[0,H)$ instead of $F$, which is also a fundamental domain of $\Gamma$ because $P_1$ is
horizontal (any fundamental domain works by periodicity, Lemma~\ref{lem:torus}). The rectangle lies in the
grid $G=[0,63/4]\times[0,55/4]$ (checked exactly). The
program divides $G$ into $63\times55$ squares of side $1/4$ and subdivides each as a quadtree (depth at
most $14$) until every leaf square $Q$, with center $q$ and half-diagonal $r_Q$, lies in one of the
disks $D(z,r)$ above; the test is $s=r-r_Q>0$ and $s^2-|q-z|^2>0$.

\emph{Arithmetic.} A first stage in floating point (not trusted) builds the tree and records for each
leaf one disk, named by $(i,j,a,b)$ with $g=aP_1+bP_2$. A second stage (trusted) walks the tree again
from the root grid, so that the leaves tile $G$ by construction and independently of the first stage;
recomputes every leaf square exactly from integers; asserts $1\le i\le\NCELLS$ and $0\le j\le \MM$; and
checks both inequalities of the test, with the radius $h_i-j\delta$ of the disk's own cell $i$, as
certain statements in Arb ball arithmetic at $96$ bits, with $P_1$, $P_2$, $c_i$, $h_i$ as exact
rationals, $\theta_l,\theta_h,\theta_m$ as exact binary numbers and $\cos\theta_m$, $\sin\theta_m$ as Arb
balls. It checks that $\theta_l\le\theta_m\le\theta_h$ and that
$\delta=\max(\theta_h-\theta_m,\theta_m-\theta_l)$ is computed exactly (an Arb ball of radius $0$), so
that $h_i-j\delta$ is an Arb enclosure of the exact radius. Finally, the trusted stage checks in exact
rational arithmetic that the boxes it has certified tile the direction interval: sorted, the first
starts at $0$, each starts exactly where the previous one ends, and the last ends at the double nearest
to $3.1416$, which exceeds $\pi$ (checked in Arb). This also checks that every bisection replaced a box
by two halves covering it. No floating-point error bound enters the trusted stage. The inequalities are
strict: they give $|q-z|<r-r_Q$, so the closed leaf square lies in the open disk $D^\circ(z,r)$, and
therefore the open disks $D^\circ(c_i+g,h_i)$ already suffice (Remark~\ref{rem:shapes}).

\emph{Result.} With $\UB$ translates ($0\le j\le\MM$), \VtwoBoxes: $\VtwoLeaves$ leaves, every one
verified in Arb, with smallest certified margin $s^2-|q-z|^2\ge \VtwoMargin$ (\VtwoTime{} on $8$
processes in our run).

\subsection{What is rigorous}
In both methods the reduction (periodicity, reversal, direction boxes and the enclosures of the
moving points) is exact mathematics, stated above. In Method~1 every quantity that credits a point as
red, and every range of $s$ and $t$ over the fundamental domain and its strips, is enclosed in
outward-rounded interval arithmetic, and the strips are checked to tile the range of $t$; the only
remaining floating-point decisions are which cells and which values of $j$ are tried, and omitting one
can only lose red points; in Method~2 every inclusion is certified in ball arithmetic and the
covering is by construction, so no floating-point error analysis is needed. Method~2 also makes
Claim~B independent of the shape of the cells (Remark~\ref{rem:shapes}). Neither method uses Claim~A,
so the near pairs play no role in Claim~B. Both programs were written with the same AI tool in the
same project, but by separate agents, the second one seeing only the data of the coloring; the
pipeline of Method~1 was also checked, in a separate AI-assisted review, on a $39$-cell predecessor coloring with equal
cells, where no error was found and its certified value was matched by a rigorously checked blue
progression. A further AI-assisted review, of the near/far rule, of \texttt{claimA\_nf.py} and of the
way both programs treat cells of different sizes (each cell with its own apothem, and no separation
assumption in Claim~B), found no error\ifnum\UB<64; it also produced the second check of Claim~A
described after Proposition~\ref{prop:claimA}\fi. Independent checks of the reductions and of the code
by others are very welcome.

\subsection{The exact value of this coloring}\label{sec:exact}
\ifnum\UB=60
The value of this coloring is exactly $60$. Theorem~\ref{thm:upper} shows that it has no blue
$\ell_{60}$, and it does contain a blue $\ell_{59}$: the points $x+ju$, $j=0,\dots,58$, with
$x=(9461029/10^6,\,264991/25000)$ and $u$ an explicit rational unit vector at about $149.53^\circ$
(file \texttt{extra\_checks/blind\_verifier\_V3/blue59\_exact.txt} of the package), are all blue. This
is checked in exact rational arithmetic, with rigorous enclosures of the unit normals $n_k$: for each
point $p=x+ju$ and each translate $c=c_i+g$ of a cell center with $|p-c|\le0.51$, the certified lower
bound on $\max_k|n_k\cdot(p-c)|-h_i$ exceeds $4.4\cdot10^{-4}$, so $p$ is at Euclidean distance more
than $4.4\cdot10^{-4}$ from that cell; every other cell is more than $0.51-0.4995=0.0105$ away. The
next point $x+59u$ is red. Thus this coloring cannot witness $k\le59$.
\else
We have not determined the exact value of this coloring, that is, whether it contains a blue
$\ell_{\MM}$; Theorem~\ref{thm:upper} does not depend on it.
\fi

\subsection{How the coloring was found}\label{sec:search}
The searches play no role in the proofs, but we describe them, including one failure, because a search
that optimizes a proxy for the verified quantity can over-fit. The configurations were found by
simulated annealing over the centers and apothems of the cells (and, in later runs, the period
lattice), with moves that shift, resize, insert or delete a cell, each followed by a relaxation that
restores the separation rule with a safety margin of $0.005$. Up to 2 October 2026 a candidate was
scored by the longest blue progression found on a sample of lines. On that day the search reported a
configuration whose longest blue progression found on that sample had $63$ points, which would have given $k\le 64$;
Method~2 with $64$ translates failed on it in $14{,}013$ direction boxes, for instance near
$25.5^\circ$, $47.4^\circ$ and $59.7^\circ$, and it contains blue progressions of at least $68$ points:
the search had over-fitted its sample of lines. We then made the score the verifier itself
(\texttt{hon.py}): for each direction $\theta$ in a fixed set of a few thousand directions (for the last
runs $3{,}930$), let $n(\theta)$ be the least number of translates $\mathrm{RED}-ju(\theta)$,
$j=0,\dots,n(\theta)-1$, for which the floating-point first stage of Method~2 reports that they cover
the torus, which accounts for every offset of the line rather than a sample; the score is
$\max_\theta n(\theta)-1$, a numerical proxy for the longest blue progression in the tested
directions. A score of $s$ therefore suggests $k\le s+1$,
which Method~2 must then prove with $s+1$ translates; and a new best configuration is accepted only after a floating-point sweep over
all $20{,}000$ direction boxes, with bisection, in which every box is covered. Directions where the sweep
fails are added to the scoring set. With this score (\texttt{mix10.py} and its successors, the last
being \texttt{mix13.py}) the score went down from $68$ to \ifnum\UB=64 $63$\else $62$\fi{} in steps of
one.\ifnum\UB=62{} The coloring used here was then obtained from the $62$-point one by a greedy step
that inserts one satellite, near one existing cell and far from all others, without moving any other
cell (\texttt{T188/q3.py}); its score is $61$, and
a floating-point sweep of all $20{,}000$ direction boxes with $62$ translates found no failure. (The
annealing variant \texttt{mix14.py} builds near pairs and satellite moves into the search.)\fi\ifnum\UB=60{}
A greedy step that inserts one satellite, near one existing cell and far from all others, without moving
any other cell (\texttt{T188/q3.py}), took the coloring with score $62$ to one with score $61$ ($k\le62$ by Method~2).
The annealing variant \texttt{mix14.py} builds near pairs into the search, with moves that insert a
satellite, resize a cell that has near partners, and turn one pair from near to far or back. From a
coloring with score $61$,
the insertion of one cell at a point of the period chosen to repair the worst directions
(\texttt{tgt.py}) gave a coloring of $90$ cells with score $60$ (Method~2 then proved $k\le61$
with $61$ translates), and \texttt{mix14.py}, started from that coloring, gave the coloring used here,
whose score is $59$.\fi{} These scores come from the search and are not certified values; \ifnum\UB=60 the exact value of the final coloring, $60$, is established
separately in Section~\ref{sec:exact}.\else the exact value of the final coloring is
not known (Section~\ref{sec:exact}).\fi{} The bound claimed in this note is for the final coloring, which passes
both verifiers of Section~\ref{sec:claimB} in their rigorous mode; the intermediate bounds $k\le62$ and
$k\le61$ above were checked with Method~2 only.

\section{Verification}\label{sec:verify}

The public package~\cite{Zen188} contains all proof certificates and verification programs; a
\texttt{README.txt} describes them, with the exact commands and expected outputs.

\emph{Lower bound.} The package contains, for each lemma, the point list, the formula in DIMACS
format, the DRAT proof and the LRAT proof. The command \texttt{bash verify\_lower\_bound.sh} first runs
\texttt{verify\_ladder.py} (Python standard library only), which checks every clause in exact integer
arithmetic: the variable count equals the number of points, the points are distinct, the only unit
clauses are $r_0$ and $r_d$, every binary clause is a pair at distance exactly $1$ or exactly an
earlier lemma distance (the order $4,3,2,6$ is hard-coded), and every $6$-clause is an exact
unit-step progression. It then runs \texttt{drat-trim} on each proof and, if \texttt{lrat-check} is
installed, checks the LRAT proofs. It exits with status $0$ only if everything passes; the whole run
takes about $5$--$11$ minutes on a laptop, almost all of it for $d=4$. The certificates for
Remark~\ref{rem:k8} (formulas, point lists, proofs and an exact clause checker for each group) are in
the folder \texttt{lower\_bound\_remark}.

\emph{Upper bound.} The programs and the candidate colorings are in the folder
\texttt{upper\_bound} (Python~3 with numpy, numba and python-flint; Linux or WSL recommended). From the
top folder of the package, the single command
\texttt{bash verify\_all.sh\ifnum\UB=60\else{} \UB\fi} checks Claim~A with both programs and Claim~B
by Method~2 for the coloring \texttt{\CFG} and prints one PASS or FAIL summary;
\texttt{bash verify\_all.sh\ifnum\UB=60\else{} \UB\fi{} full} also runs Method~1 and the checks of the
lower bound.\ifnum\UB=60{} Since the computation of Method~1 for this coloring takes several hours, the
package contains all its records; \texttt{full} re-validates and combines them with
\texttt{combine\_k60.py} and recomputes three of them from scratch (\texttt{recheck\_records.py}), which
must give identical values.\fi
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Program & Checks (runtime)\\
\midrule
\texttt{claimA\_nf.py \CFG} & Claim A, exact rationals and Arb (minutes)\\
\texttt{indep\_nearfar.py \CFG} & Claim A, exact rationals only (minutes)\\
\texttt{claimB\_arb.py 40000 \UB{} 14 10 1} & Claim B, Method 2 (about $10$--$20$ min, $8$ processes)\\
\ifnum\UB=60
\texttt{combine\_k60.py}, \texttt{recheck\_records.py} & Claim B, Method 1, shipped records (about $5$ min)\\
\texttt{cert.py}, \texttt{refine\_boxes.py}, \texttt{vpoly2.py} & Claim B, Method 1, recomputed (several hours, $8$ cores)\\
\else
\texttt{cert.py}, \texttt{refine\_boxes.py}, \texttt{final\_m.py} & Claim B, Method 1 (about $1$ h, $8$ cores)\\
\fi
\bottomrule
\end{tabular}
\end{center}
The full command lines are in \texttt{README.txt}; each program exits with a nonzero status on
failure.

\section*{Use of AI tools}

The computations, the verification programs and drafts of this text were produced with AI tools
(Claude Code, by Anthropic) under the author's direction. The two upper-bound verifiers were written in
separate Claude Code sessions, the second one from the data of the coloring alone, and the earlier
upper-bound pipeline was checked in a further session; these are not independent in the
sense of different authors or different AI systems. A different AI system (ChatGPT, by OpenAI) was used
to check the work: it reviewed an earlier version of the manuscript and of the upper-bound code, and for the
lower bound it regenerated the point sets of Section~\ref{sec:sets}, checked every clause of the four
formulas in exact arithmetic and re-solved all four as unsatisfiable with its own SAT solver. The
geometric reductions in Sections~\ref{sec:proof}, \ref{sec:colouring} and~\ref{sec:claimB} can be checked by
hand; the finite computational assertions require the public certificates and programs, which check them
independently of how they were found. Independent checks by others are very welcome. The
author takes responsibility for the content.

\section*{Acknowledgements}

We thank Thomas Bloom for maintaining \url{https://www.erdosproblems.com}, where we learned of the
problem. The lower bound rests on the work of Tsaturian~\cite{Tsa17} and of Arman and
Tsaturian~\cite{AT17}. The upper bound builds on the cell colorings of Currier, Mody, Xie and
Zhang~\cite{CMXZ26}, from whom the framework of red convex cells of diameter less than $1$ and the
hexagonal cells of our first coloring come. We are grateful to Gabriel Currier for the suggestion to
use red cells of different sizes, with smaller cells in the gaps (private communication, 1 October
2026), and for helpful comments on the background section and the exposition. We are not
aware of the bounds $k\ge7$ or $k\le \UB$ in the literature and would be grateful to be corrected.

\section*{Data availability}

The proof certificates, verification programs and verification logs are available at Zenodo~\cite{Zen188}, \DOI{}, as a single archive. The search programs named in Section~\ref{sec:search} are not part of the proof; they are available on request.

\appendix
\section{The centers and apothems of the red cells}\label{app:centres}

The $\NCELLS$ centers $c_i=(x_i,y_i)$ and apothems $h_i$ of Section~\ref{sec:colouring}. All decimals
are exact (every coordinate is a rational number with denominator dividing $10^6$, and every apothem
one with denominator dividing $10^4$); the same numbers are given as fractions in \texttt{\CFG} in the
package.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rlll@{\qquad}rlll@{\qquad}rlll@{}}
\toprule
$i$ & $x_i$ & $y_i$ & $h_i$ & $i$ & $x_i$ & $y_i$ & $h_i$ & $i$ & $x_i$ & $y_i$ & $h_i$\\
\midrule
1 & 1.643662 & 2.69228 & 0.4952 & 31 & 18.108003 & 6.593659 & 0.4952 & 61 & 16.773541 & 13.165869 & 0.0336\\
2 & 16.00296 & 1.135099 & 0.4952 & 32 & 17.914106 & 4.596132 & 0.4952 & 62 & 4.684073 & 1.489866 & 0.0767\\
3 & 4.438848 & 6.114078 & 0.4952 & 33 & 19.567752 & 8.204132 & 0.4952 & 63 & 7.027833 & 11.36304 & 0.1347\\
4 & 3.981979 & 3.44783 & 0.466 & 34 & 20.9685 & 10.566792 & 0.4952 & 64 & 7.612312 & 11.566914 & 0.036\\
5 & 6.605805 & 7.228759 & 0.4952 & 35 & 22.43376 & 12.982768 & 0.4048 & 65 & 12.490386 & 2.776296 & 0.2729\\
6 & 7.716638 & 9.844303 & 0.4952 & 36 & 10.922264 & 1.630544 & 0.4952 & 66 & 22.680805 & 13.305316 & 0.1505\\
7 & 9.146902 & 11.384647 & 0.4952 & 37 & 12.209147 & 4.867126 & 0.4952 & 67 & 9.402424 & 13.362098 & 0.1654\\
8 & 3.165274 & 0.918178 & 0.4952 & 38 & 17.371304 & 8.984784 & 0.4952 & 68 & 22.81991 & 12.821319 & 0.1538\\
9 & 6.142905 & 4.933719 & 0.4952 & 39 & 13.930584 & 11.615075 & 0.4952 & 69 & 12.389463 & 2.538846 & 0.0462\\
10 & 6.0717 & 2.26965 & 0.4952 & 40 & 8.464311 & 7.98506 & 0.4952 & 70 & 12.663654 & 2.79917 & 0.0745\\
11 & 11.137547 & 12.123226 & 0.4952 & 41 & 16.228019 & 5.679142 & 0.4952 & 71 & 12.306428 & 2.522171 & 0.0793\\
12 & 8.280466 & 5.989564 & 0.4952 & 42 & 10.406841 & 5.4456 & 0.385 & 72 & 12.769293 & 2.712419 & 0.036\\
13 & 10.320321 & 9.74786 & 0.4952 & 43 & 16.727153 & 12.552956 & 0.1361 & 73 & 12.208966 & 2.535072 & 0.0316\\
14 & 8.360547 & 3.716225 & 0.4952 & 44 & 11.767153 & 8.562078 & 0.3569 & 74 & 12.524255 & 2.49096 & 0.0521\\
15 & 10.360885 & 7.337907 & 0.4952 & 45 & 17.439105 & 11.138879 & 0.3569 & 75 & 12.504037 & 2.51555 & 0.1181\\
16 & 13.215777 & 13.4872 & 0.4952 & 46 & 7.37859 & 11.493868 & 0.1778 & 76 & 12.748516 & 2.64957 & 0.0337\\
17 & 12.40706 & 10.313278 & 0.4952 & 47 & 12.522407 & 3.011397 & 0.357 & 77 & 7.816839 & 10.27831 & 0.0441\\
18 & 15.26011 & 13.471304 & 0.4952 & 48 & 16.373436 & 4.042663 & 0.1123 & 78 & 8.050466 & 9.538085 & 0.0421\\
19 & 8.825516 & 1.435327 & 0.4952 & 49 & 19.71351 & 11.727297 & 0.1824 & 79 & 9.950073 & 5.287121 & 0.0948\\
20 & 10.357865 & 3.553369 & 0.4952 & 50 & 9.648667 & 13.436412 & 0.2773 & 80 & 8.12398 & 9.762741 & 0.0793\\
21 & 12.589453 & 6.888756 & 0.4952 & 51 & 21.060902 & 12.174294 & 0.1047 & 81 & 12.715871 & 2.594633 & 0.0408\\
22 & 14.188351 & 8.733841 & 0.4952 & 52 & 14.445994 & 6.835849 & 0.1315 & 82 & 12.867842 & 2.977564 & 0.0793\\
23 & 15.633475 & 10.558684 & 0.4952 & 53 & 6.055626 & 8.927469 & 0.2787 & 83 & 12.841407 & 2.804441 & 0.0361\\
24 & 14.220512 & 5.163513 & 0.4952 & 54 & 12.352055 & 2.943816 & 0.3943 & 84 & 12.81595 & 2.756065 & 0.0433\\
25 & 18.355625 & 12.762509 & 0.4952 & 55 & 5.619897 & 8.651821 & 0.1952 & 85 & 12.844534 & 2.860493 & 0.0483\\
26 & 15.875031 & 7.651755 & 0.4952 & 56 & 16.481337 & 12.386684 & 0.1277 & 86 & 12.890076 & 3.104215 & 0.0312\\
27 & 12.438138 & 0.112866 & 0.4952 & 57 & 12.362684 & 2.653382 & 0.178 & 87 & 9.072667 & 13.238957 & 0.0933\\
28 & 19.011327 & 10.136359 & 0.4952 & 58 & 16.375648 & 12.119276 & 0.08 & 88 & 12.356009 & 2.437378 & 0.0302\\
29 & 14.927775 & 3.288526 & 0.4952 & 59 & 10.009891 & 5.485076 & 0.1602 & 89 & 5.600397 & 8.434584 & 0.0372\\
30 & 14.019288 & 1.419433 & 0.4952 & 60 & 9.259388 & 13.084942 & 0.1891 & 90 & 9.538187 & 13.225333 & 0.3555\\
\bottomrule
\end{tabular}
\end{center}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}